\documentclass[aps,prapplied,twocolumn,superscriptaddress,floatfix,longbibliography]{revtex4-2}

\usepackage{amsmath,amssymb,amsfonts}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Torus-Quotient Dual-Rail Bivariate Bicycle Quantum Memories Under Persistent-Vacuum Erasure Physics},
  pdfauthor={Robert Kadlec}
}

\newcommand{\LockShaFull}{\texttt{b49eb8f495315d73\allowbreak 76d5d79e0af1edd6\allowbreak 471b32ec686ac7eb\allowbreak b75f259eb4662fab}}
\newcommand{\ProdShaFull}{\texttt{72d80c861b7f2e0b\allowbreak 934d7566d9da672a\allowbreak 5e873ee7f4322056\allowbreak ab0b44b9756fa2fa}}
\newcommand{\StimVer}{1.16.0}
\newcommand{\ScipyVer}{1.18.1}
\newcommand{\LdpcVer}{2.4.1}
\newcommand{\PSeventyTwoVerdict}{\textbf{PASS}}
\newcommand{\PFortyEightVerdict}{\textbf{FAIL}}
\newcommand{\ConvMsFiveFails}{16}
\newcommand{\ConvMsSixTwoFiveFails}{8}
\newcommand{\ConvMsSevenFiveFails}{16}
\newcommand{\ConvOsdSixFails}{23}
\newcommand{\PSeventyTwoXFails}{7}
\newcommand{\PSeventyTwoZFails}{2}
\newcommand{\PSeventyTwoXNaive}{15}
\newcommand{\PSeventyTwoZNaive}{15}
\newcommand{\PSeventyTwoXPR}{\ensuremath{1.17 \times 10^{-4}}}
\newcommand{\PSeventyTwoZPR}{\ensuremath{3.33 \times 10^{-5}}}
\newcommand{\PSeventyTwoXHi}{\ensuremath{2.61 \times 10^{-4}}}
\newcommand{\PSeventyTwoZHi}{\ensuremath{1.35 \times 10^{-4}}}
\newcommand{\PSeventyTwoXPerUs}{\ensuremath{3.78 \times 10^{-6}}}
\newcommand{\PSeventyTwoZPerUs}{\ensuremath{1.08 \times 10^{-6}}}
\newcommand{\PSeventyTwoFiveXPR}{\ensuremath{4.59 \times 10^{-4}}}
\newcommand{\PSeventyTwoFiveXHi}{\ensuremath{8.80 \times 10^{-4}}}
\newcommand{\PSeventyTwoFiveZPR}{\ensuremath{4.17 \times 10^{-5}}}
\newcommand{\PSeventyTwoFiveZHi}{\ensuremath{2.66 \times 10^{-4}}}
\newcommand{\PFortyEightFiveXPR}{\ensuremath{2.36 \times 10^{-3}}}
\newcommand{\PFortyEightFiveZPR}{\ensuremath{2.92 \times 10^{-4}}}
\newcommand{\PFortyEightXFails}{52}
\newcommand{\PFortyEightZFails}{13}
\newcommand{\PFortyEightXNaive}{48}
\newcommand{\PFortyEightZNaive}{57}
\newcommand{\PFortyEightXPR}{\ensuremath{8.71 \times 10^{-4}}}
\newcommand{\PFortyEightZPR}{\ensuremath{2.17 \times 10^{-4}}}
\newcommand{\PFortyEightXHi}{\ensuremath{1.18 \times 10^{-3}}}
\newcommand{\PFortyEightZHi}{\ensuremath{3.95 \times 10^{-4}}}

\newcommand{\PTwentyFourXFails}{462}
\newcommand{\PTwentyFourZFails}{68}
\newcommand{\PTwentyFourXNaive}{566}
\newcommand{\PTwentyFourZNaive}{474}
\newcommand{\PTwentyFourXPR}{\ensuremath{2.17 \times 10^{-2}}}
\newcommand{\PTwentyFourZPR}{\ensuremath{2.88 \times 10^{-3}}}
\newcommand{\StoredXFails}{2000}
\newcommand{\StoredZFails}{1828}

\newcommand{\StoredZPR}{\ensuremath{1.85 \times 10^{-1}}}

\newcommand{\UnvirtHi}{\ensuremath{1.83 \times 10^{-4}}}
\newcommand{\BBTwelveXFails}{547}
\newcommand{\BBTwelveZFails}{220}

\newcommand{\BBTwelveZNaivePct}{\ensuremath{27.6\%}}
\newcommand{\BBTwelveZRefillPct}{\ensuremath{11.0\%}}

\newcommand{\BBTwentyFourZNaivePct}{\ensuremath{6.5\%}}
\newcommand{\BBTwentyFourZRefillPct}{\ensuremath{2.55\%}}

\newcommand{\BBStoredXFails}{1841}
\newcommand{\BBStoredZFails}{1131}
\newcommand{\SameDecPSeventyTwoXRatio}{1.36}
\newcommand{\SameDecPFortyEightXRatio}{1.35}
\newcommand{\SameDecPFortyEightZRatio}{14.3}
\newcommand{\SameDecPTwentyFourXRatio}{1.50}
\newcommand{\SameDecPTwentyFourZRatio}{28.3}
\newcommand{\MixedPSeventyTwoXRatio}{0.64}
\newcommand{\MixedPFortyEightXRatio}{1.47}
\newcommand{\MixedPFortyEightZRatio}{3.25}
\newcommand{\MixedPTwentyFourZRatio}{3.66}
\newcommand{\RecovPSeventyTwoZPRRatio}{7.5}
\newcommand{\RecovPFortyEightZPRRatio}{4.4}
\newcommand{\RecovPTwentyFourZPRRatio}{7.7}
\newcommand{\SameDecPFortyEightZRatioCI}{\ensuremath{[4.89,\, 50.72]}}
\newcommand{\SameDecPTwentyFourZRatioCI}{\ensuremath{[20.29,\, 40.05]}}
\newcommand{\SameDecPSeventyTwoZRatioCI}{\ensuremath{[3.51,\, \infty)}}
\newcommand{\SameDecPTwentyFourXRatioCI}{\ensuremath{[1.29,\, 1.73]}}
\newcommand{\SameDecPSeventyTwoXRatioCI}{\ensuremath{[0.43,\, 4.10]}}
\newcommand{\SameDecPFortyEightXRatioCI}{\ensuremath{[0.73,\, 2.48]}}
\newcommand{\MixedPFortyEightZRatioCI}{\ensuremath{[0.73,\, 15.67]}}
\newcommand{\MixedPTwentyFourZRatioCI}{\ensuremath{[2.17,\, 6.11]}}
\newcommand{\MixedPFortyEightXRatioCI}{\ensuremath{[0.80,\, 2.65]}}
\newcommand{\MixedPSeventyTwoXRatioCI}{\ensuremath{[0.13,\, 2.44]}}
\newcommand{\SurrPFortyEightVTwoXRatio}{2.75}
\newcommand{\SurrPFortyEightVTwoXRatioCI}{\ensuremath{[1.78,\, 4.29]}}
\newcommand{\SurrPFortyEightVTwoZRatio}{2.25}
\newcommand{\SurrPFortyEightVTwoZRatioCI}{\ensuremath{[0.57,\, 9.95]}}
\newcommand{\SurrPFortyEightOracleXRatio}{10.2}
\newcommand{\SurrPFortyEightOracleXRatioCI}{\ensuremath{[3.43,\, 38.01]}}
\newcommand{\SurrPSeventyTwoOracleXRatio}{11.0}
\newcommand{\SurrPSeventyTwoOracleXRatioCI}{\ensuremath{[1.58,\, 210.0]}}
\newcommand{\SwBTTwoThousandXRatio}{8.7}
\newcommand{\SwBTTwoThousandXRatioCI}{\ensuremath{[5.37,\, 14.09]}}
\newcommand{\SwBTTwoThousandZRatio}{29.7}
\newcommand{\SwBTTwoThousandZRatioCI}{\ensuremath{[9.79,\, 108.3]}}
\newcommand{\SameDecPSeventyTwoXFisherP}{0.38}
\newcommand{\SameDecPFortyEightXFisherP}{0.12}
\newcommand{\MixedPFortyEightZFisherP}{0.0091}
\newcommand{\MixedPFortyEightXFisherP}{0.043}
\newcommand{\MixedPFortyEightXHolmP}{0.086}
\newcommand{\MixedPSeventyTwoXFisherP}{0.33}
\newcommand{\SurrPFortyEightVTwoZFisherP}{0.075}
\newcommand{\UnvirtVsPSeventyTwoXFisherP}{0.20}
\newcommand{\UnvirtVsPSeventyTwoZFisherP}{1.00}

\newcommand{\PFortyEightZNaivePR}{\ensuremath{9.55 \times 10^{-4}}}

\newcommand{\PTwentyFourZNaivePR}{\ensuremath{2.23 \times 10^{-2}}}
\newcommand{\SurrPSeventyTwoXPR}{\ensuremath{1.84 \times 10^{-4}}}
\newcommand{\SurrPSeventyTwoOracleXPR}{\ensuremath{1.67 \times 10^{-5}}}
\newcommand{\SurrPFortyEightXPR}{\ensuremath{5.94 \times 10^{-4}}}
\newcommand{\SurrPFortyEightZPR}{\ensuremath{6.67 \times 10^{-5}}}
\newcommand{\SurrPFortyEightOracleXPR}{\ensuremath{5.84 \times 10^{-5}}}
\newcommand{\SurrPFortyEightVTwoXPR}{\ensuremath{1.63 \times 10^{-3}}}
\newcommand{\SurrPFortyEightVTwoZPR}{\ensuremath{1.50 \times 10^{-4}}}
\newcommand{\SurrPTwentyFourZPR}{\ensuremath{7.87 \times 10^{-4}}}
\newcommand{\SwXkerrFiveEFiveX}{\ensuremath{5.01 \times 10^{-4}}}
\newcommand{\SwXkerrOneEFourX}{\ensuremath{1.85 \times 10^{-3}}}
\newcommand{\SwXkerrOneEThreeX}{\ensuremath{3.52 \times 10^{-1}}}
\newcommand{\SwPswapFiveEFourX}{\ensuremath{6.69 \times 10^{-4}}}
\newcommand{\SwPswapOneEThreeX}{\ensuremath{2.15 \times 10^{-3}}}
\newcommand{\SwPswapFiveEThreeX}{\ensuremath{1.37 \times 10^{-1}}}
\newcommand{\SwBTTwoHundredX}{\ensuremath{7.07 \times 10^{-2}}}
\newcommand{\SwBTTwoHundredZ}{\ensuremath{3.84 \times 10^{-2}}}
\newcommand{\SwBTTwoThousandX}{\ensuremath{5.14 \times 10^{-3}}}
\newcommand{\SwBTTwoThousandZ}{\ensuremath{1.98 \times 10^{-3}}}

\newcommand{\TableArchitectures}{%
\begin{table*}[t]
\caption{Compiled Gross [[144,12,12]] and BB-72 [[72,12,6]] architectures verified by strict 3-round emitted-swap residency replay, Lean~4.16.0 $f_y=1$ graph counting, and HiGHS sequential 1-round hook-proxy MILP. Inter-port coupler counts exclude the $288$ ($144$ on BB-72) local memory-to-port beamsplitters. $^\dagger$The static 1-round hook proxy assumes all $X$-checks complete before $Z$-checks start and is exact only for sequential folded schedules; interleaved depth-7 and stored-checks schedules are marked N/A (Bravyi \emph{et al.}~\cite{bravyi2024} established the upper bound $d_{\mathrm{circ}} \le 6$ for interleaved BB-72 depth-7 and conjectured distance preservation $d_{\mathrm{circ}}=6$; static 1-round Pauli-hook distances do not certify multi-round circuit-level distance under persistent vacuum erasure). For Gross sequential schedules, 15\,s HiGHS dual lower bounds remain unclosed (UB witnesses are GF(2)-verified).}
\label{tab:arch}
\scriptsize
\begin{ruledtabular}
\begin{tabular}{llccccccc}
Code & Architecture & $P_{\mathrm{tot}}$ & Modes (D/C) & Inter-port Cpl (deg) & Swaps (r0/st) & $T_{\mathrm{st}}$ ($\mu$s) & Seq.\ 1r-Hook $(X,Z)$ & Resid. \\
\hline
BB-72 & Unvirtualized (depth-7) & 144 & 2/2 & 432 (6) & 0/0 & 4.61 & N/A$^\dagger$ & PASS \\
BB-72 & Stored-Checks Disjoint & 12 & 24/24 & 24 (4) & 1986/1992 & 109.56 & N/A$^\dagger$ & PASS \\
BB-72 & Unshifted Ablation ($0\bmod\ell$) & 12 & 24/2 & 36 (6) & 846/852 & 95.76 & (6,6) [OPT] & PASS \\
BB-72 & Quotient-Reuse (v2 order) & 12 & 24/2 & 24 (4) & 858/864 & 96.36 & (5,5) [OPT] & PASS \\
BB-72 & Quotient-Reuse (v3 order) & 12 & 24/2 & 24 (4) & 846/852 & 95.76 & (6,6) [OPT] & PASS \\
BB-72 & Quotient-Reuse (v3 order) & 24 & 12/2 & 72 (6) & 672/684 & 47.58 & (6,6) [OPT] & PASS \\
BB-72 & Quotient-Reuse (v3 order) & 36 & 8/2 & 144 (8) & 582/600 & 30.92 & (6,6) [OPT] & PASS \\
Gross & Unvirtualized (depth-7) & 288 & 2/2 & 864 (6) & 0/0 & 4.61 & N/A$^\dagger$ & PASS \\
Gross & Stored-Checks Disjoint & 24 & 24/24 & 48 (4) & 3972/3984 & 109.56 & N/A$^\dagger$ & PASS \\
Gross & Unshifted Ablation ($0\bmod\ell$) & 24 & 24/2 & 84 (7) & 1692/1704 & 95.76 & (2..12,2..12) & PASS \\
Gross & Quotient-Reuse (v2 order) & 24 & 24/2 & 48 (4) & 1716/1728 & 96.36 & (1..9,2..9) & PASS \\
Gross & Quotient-Reuse (v3 order) & 24 & 24/2 & 48 (4) & 1692/1704 & 95.76 & (2..12,2..12) & PASS \\
Gross & Quotient-Reuse (v3 order) & 48 & 12/2 & 144 (6) & 1344/1368 & 47.58 & (2..12,2..12) & PASS \\
Gross & Quotient-Reuse (v3 order) & 72 & 8/2 & 288 (8) & 1164/1200 & 30.92 & (2..12,2..12) & PASS \\
\end{tabular}
\end{ruledtabular}
\end{table*}%
}

\newcommand{\TableVacuumPrimary}{%
\begin{table*}[t]
\caption{Claim-bearing persistent-$|00\rangle$-vacuum \texttt{TableauSimulator} memory results on Gross [[144,12,12]] ($T=12$ rounds, frozen $n_{\mathrm{chunks}}=16$, Refill-Aware Heuristic Pooled-Flag BP-OSD). A logical block failure occurs whenever any of the $k=12$ logical observables in the tested basis mismatches the decoded prediction; per-round rate is $g_{12}(p_{\mathrm{block}})=1-(1-p_{\mathrm{block}})^{1/12}$. Primary $M=2$ family ($P=72, 48$, $2/20\,\mathrm{ms}$, 5\,000 shots/sector) is evaluated against simultaneous $\alpha_{\mathrm{each}}=0.0125$ Clopper--Pearson upper bound $p_{\mathrm{round}}^{\mathrm{hi},9875} < 10^{-3}$ in both sectors. Same-sample naive-DEM failures are reported in parentheses where evaluated. Displayed $95\%$ CIs are rounded outward to one decimal place (all pass/fail decisions use full double-precision bounds). $^\ddagger$Empirical saturation at $2\,000/2\,000$ block failures ($g_{12}(1)=1$ is well-defined and saturates at $1$; exact $95\%$ CI $[0.408, 1]$, outward-rounded $[4.0\times 10^{-1}, 1.0\times 10^{0}]$; saturation does not imply unit physical error per round because uniform $12$-bit logical failure rate $4095/4096$ corresponds to $g_{12}=0.5$).}
\label{tab:vacuum}
\scriptsize
\begin{ruledtabular}
\begin{tabular}{llccccccc}
Configuration & Basis & Shots & Fails (Naive) & $p_{\mathrm{round}}$ & 95\% CI & $p_{\mathrm{round}}^{\mathrm{hi},9875}$ & $p_{\mathrm{per}\,\mu\mathrm{s}}$ ($\mu\mathrm{s}^{-1}$) & Surr. $p_{\mathrm{round}}$ \\
\hline
Gross $P{=}72$ (2/20 ms, Prim.) & X & 5000 & 7 (15) & \ensuremath{1.17 \times 10^{-4}} & [\ensuremath{4.6 \times 10^{-5}}, \ensuremath{2.5 \times 10^{-4}}] & \ensuremath{2.61 \times 10^{-4}} & \ensuremath{3.78 \times 10^{-6}} & \ensuremath{1.84 \times 10^{-4}} \\
Gross $P{=}72$ (2/20 ms, Prim.) & Z & 5000 & 2 (15) & \ensuremath{3.33 \times 10^{-5}} & [\ensuremath{4.0 \times 10^{-6}}, \ensuremath{1.3 \times 10^{-4}}] & \ensuremath{1.35 \times 10^{-4}} & \ensuremath{1.08 \times 10^{-6}} & \ensuremath{0} \\
Gross $P{=}48$ (2/20 ms, Prim.) & X & 5000 & 52 (48) & \ensuremath{8.71 \times 10^{-4}} & [\ensuremath{6.5 \times 10^{-4}}, \ensuremath{1.2 \times 10^{-3}}] & \ensuremath{1.18 \times 10^{-3}} & \ensuremath{1.83 \times 10^{-5}} & \ensuremath{5.94 \times 10^{-4}} \\
Gross $P{=}48$ (2/20 ms, Prim.) & Z & 5000 & 13 (57) & \ensuremath{2.17 \times 10^{-4}} & [\ensuremath{1.1 \times 10^{-4}}, \ensuremath{3.8 \times 10^{-4}}] & \ensuremath{3.95 \times 10^{-4}} & \ensuremath{4.56 \times 10^{-6}} & \ensuremath{6.67 \times 10^{-5}} \\
Gross $P{=}72$ (2/5 ms) & X & 2000 & 11 & \ensuremath{4.59 \times 10^{-4}} & [\ensuremath{2.2 \times 10^{-4}}, \ensuremath{8.3 \times 10^{-4}}] & \ensuremath{8.80 \times 10^{-4}} & \ensuremath{1.49 \times 10^{-5}} & --- \\
Gross $P{=}72$ (2/5 ms) & Z & 2000 & 1 & \ensuremath{4.17 \times 10^{-5}} & [\ensuremath{1.0 \times 10^{-6}}, \ensuremath{2.4 \times 10^{-4}}] & \ensuremath{2.66 \times 10^{-4}} & \ensuremath{1.35 \times 10^{-6}} & --- \\
Gross $P{=}48$ (2/5 ms) & X & 2000 & 56 & \ensuremath{2.36 \times 10^{-3}} & [\ensuremath{1.7 \times 10^{-3}}, \ensuremath{3.1 \times 10^{-3}}] & \ensuremath{3.17 \times 10^{-3}} & \ensuremath{4.97 \times 10^{-5}} & --- \\
Gross $P{=}48$ (2/5 ms) & Z & 2000 & 7 & \ensuremath{2.92 \times 10^{-4}} & [\ensuremath{1.1 \times 10^{-4}}, \ensuremath{6.1 \times 10^{-4}}] & \ensuremath{6.52 \times 10^{-4}} & \ensuremath{6.14 \times 10^{-6}} & --- \\
Gross $P{=}48$ (check\_high) & X & 2000 & 16 & \ensuremath{6.69 \times 10^{-4}} & [\ensuremath{3.8 \times 10^{-4}}, \ensuremath{1.1 \times 10^{-3}}] & \ensuremath{1.15 \times 10^{-3}} & \ensuremath{1.41 \times 10^{-5}} & \ensuremath{4.93 \times 10^{-4}} \\
Gross $P{=}48$ (check\_high) & Z & 2000 & 4 & \ensuremath{1.67 \times 10^{-4}} & [\ensuremath{4.5 \times 10^{-5}}, \ensuremath{4.3 \times 10^{-4}}] & \ensuremath{4.70 \times 10^{-4}} & \ensuremath{3.51 \times 10^{-6}} & \ensuremath{6.67 \times 10^{-5}} \\
Gross $P{=}24$ (2/20 ms) & X & 2000 & 462 (566) & \ensuremath{2.17 \times 10^{-2}} & [\ensuremath{1.9 \times 10^{-2}}, \ensuremath{2.4 \times 10^{-2}}] & \ensuremath{2.40 \times 10^{-2}} & \ensuremath{2.26 \times 10^{-4}} & \ensuremath{1.83 \times 10^{-2}} \\
Gross $P{=}24$ (2/20 ms) & Z & 2000 & 68 (474) & \ensuremath{2.88 \times 10^{-3}} & [\ensuremath{2.2 \times 10^{-3}}, \ensuremath{3.7 \times 10^{-3}}] & \ensuremath{3.76 \times 10^{-3}} & \ensuremath{3.01 \times 10^{-5}} & \ensuremath{7.87 \times 10^{-4}} \\
Gross Stored-Disj. $P{=}24$ & X & 2000 & 2000 (2000) & \ensuremath{1.00 \times 10^{0}}$^\ddagger$ & [\ensuremath{4.0 \times 10^{-1}}, \ensuremath{1.0 \times 10^{0}}] & \ensuremath{1.00 \times 10^{0}} & \ensuremath{9.13 \times 10^{-3}} & \ensuremath{4.69 \times 10^{-1}} \\
Gross Stored-Disj. $P{=}24$ & Z & 2000 & 1828 (1956) & \ensuremath{1.85 \times 10^{-1}} & [\ensuremath{1.7 \times 10^{-1}}, \ensuremath{2.0 \times 10^{-1}}] & \ensuremath{1.96 \times 10^{-1}} & \ensuremath{1.69 \times 10^{-3}} & \ensuremath{1.17 \times 10^{-1}} \\
Gross Unvirtualized & X & 2000 & 0 & \ensuremath{0} & [\ensuremath{0}, \ensuremath{1.6 \times 10^{-4}}] & \ensuremath{1.83 \times 10^{-4}} & \ensuremath{0} & \ensuremath{0} \\
Gross Unvirtualized & Z & 2000 & 0 & \ensuremath{0} & [\ensuremath{0}, \ensuremath{1.6 \times 10^{-4}}] & \ensuremath{1.83 \times 10^{-4}} & \ensuremath{0} & \ensuremath{0} \\
\end{tabular}
\end{ruledtabular}
\end{table*}%
}

\newcommand{\TableDelayMedia}{%
\begin{table}[t]
\caption{Physical $5\,\mathrm{GHz}$ microwave and $1550\,\mathrm{nm}$ optical delay-medium attenuation benchmark normalized to a $50\,\mu\mathrm{s}$ round (coax group velocity $v_g = 0.2\,\mathrm{km}/\mu\mathrm{s}$; optical conversion range is illustrative and omits two-way transduction penalty from the fiber loss column; the $Q_i = 1.7\times 10^6$ Al coax row combines the resonator-$Q_i$ attenuation benchmark of Ref.~\cite{huang2026scibull} with indium-join interconnect context~\cite{nbti2024}; $T_1 < 2\,\mathrm{ms}$ is not QEC-simulated).}
\label{tab:media}
\scriptsize
\begin{ruledtabular}
\begin{tabular}{lcccc}
Medium & dB/$\mu$s & $50\,\mu$s loss & Conv. & Footprint \\
\hline
3D Cavity (25.6 ms)~\cite{milul2023} & 0.0002 & 0.2\% & 0 dB & cm-scale \\
3D Dual-Rail (2 ms) [Target] & 0.0022 & 2.5\% & 0 dB & cm-scale \\
3D Cascaded (1 ms)~\cite{cascadedram2025} & 0.0043 & 4.9\% & 0 dB & cm-scale \\
HBAR Acoustic~\cite{hbar2026} & 0.0109 & 11.8\% & 0 dB & mm-scale \\
DNANF Hollow Fiber~\cite{petrovich2025} & 0.0273 & 27.0\% & 0.2-3 dB & 15 km \\
SC Al Coax (64 m)~\cite{qiu2025scibull} & 0.0640 & 52.1\% & 0 dB & 10 km \\
SC Al Coax (In-join)~\cite{huang2026scibull,nbti2024} & 0.0803 & 60.3\% & 0 dB & 10 km \\
NbTi/PTFE Coax~\cite{niu2023coax} & 1.3644 & 100.0\% & 0 dB & 10 km \\
\end{tabular}
\end{ruledtabular}
\end{table}%
}

\begin{document}

\title{Torus-Quotient Dual-Rail Bivariate Bicycle Quantum Memories Under Persistent-Vacuum Erasure Physics}

\author{Robert Kadlec}
\affiliation{Masaryk University, Brno, Czech Republic\\
ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}}

\date{December 28, 2026}

\begin{abstract}
Bivariate bicycle (BB) quantum low-density parity-check codes offer high encoding rates and strong logical protection, yet unvirtualized Gross $[[144,12,12]]$ layouts require $288$ active qubits with degree-$6$ Tanner-graph connectivity ($864$ Tanner-graph couplers, including $288$ long-range non-planar). Inspired by 2.5D multimode cavity memories and erasure-biased dual-rail qubits, we analyze a $y$-fiber torus-quotient folding architecture combining a cyclic $Z$-check port shift ($-3 \bmod \ell$), sequential check-port reuse across waves, and a separated-block CNOT schedule $(A_1,A_2,A_3,B_3,B_2,B_1)$. Machine-checked Lean~4.16.0 proofs establish exact inter-port coupler counts at maximal folding ($f_y=1$, $P=24$): $48$ degree-$4$ vs.\ $84$ degree-$7$ unshifted ($1.75\times$), while compiled schedules yield $144$ vs.\ $192$ ($1.33\times$) at $P=48$ and $288$ vs.\ $324$ ($1.125\times$) at $P=72$ (excluding $288$ local memory-to-port beamsplitters). Within sequential folded schedules on BB-72 $[[72,12,6]]$, exact HiGHS mixed-integer linear programming proves that porting Bravyi's per-check ordering (\texttt{v2order}) degrades static one-round Pauli-hook distance to $(5,5)$, whereas separated-block \texttt{v3} ordering restores $(6,6)$ (Bravyi \emph{et al.} proved $d_{\mathrm{circ}}\le 6$ and conjectured distance preservation for their interleaved depth-$7$ circuit; static one-round hook distances do not certify multi-round persistent-vacuum circuit distance). Simulating physical dual-rail loss in a persistent-$|00\rangle$-vacuum \texttt{TableauSimulator} exposes a $\SameDecPFortyEightZRatio\times$--$\SameDecPTwentyFourZRatio\times$ Memory-$Z$ per-round logical error rate ($p_{\mathrm{round}}$) inflation vs.\ Stim's \texttt{HERALDED\_ERASE} surrogate under identical naive detector-error-model (DEM) decoding, mitigated by $\RecovPFortyEightZPRRatio\times$--$\RecovPTwentyFourZPRRatio\times$ in $p_{\mathrm{round}}$ by a Refill-Aware Heuristic Pooled-Flag BP-OSD decoder. For Gross ($T=12$, $T_1/T_\phi = 2/20\,\mathrm{ms}$, $5\,000$ shots/sector, Bonferroni $\alpha_{\mathrm{each}}=0.0125$ upper-bound target $<10^{-3}$), $P=72$ ($30.92\,\mu\mathrm{s}$) passes both sectors ($X$: $\PSeventyTwoXPR$, upper bound $\PSeventyTwoXHi$; $Z$: $\PSeventyTwoZPR$, upper bound $\PSeventyTwoZHi$; holding at $T_\phi=5\,\mathrm{ms}$), whereas $P=48$ ($47.58\,\mu\mathrm{s}$) passes $Z$ ($\PFortyEightZPR$, upper bound $\PFortyEightZHi$) but misses the upper bound in $X$ ($\PFortyEightXPR$, upper bound $\PFortyEightXHi$). Surrogate sweeps map cross-Kerr, swap, and check-encoding sensitivities, and a $50\,\mu\mathrm{s}$ attenuation benchmark separates millisecond 3D cavities ($0.2\%$--$4.9\%$) from HBARs ($11.8\%$) and traveling-wave delay lines ($27\%$--$100\%$).
\end{abstract}

\maketitle

\section{Introduction}

Bivariate bicycle (BB) quantum low-density parity-check (qLDPC) codes—including the Gross $[[144,12,12]]$ and BB-72 $[[72,12,6]]$ codes—deliver an order-of-magnitude qubit-overhead advantage over surface codes while maintaining weight-$6$ parity checks and high circuit-level thresholds~\cite{bravyi2024}. Translating these codes onto superconducting hardware remains challenging because their Tanner graphs have degree $6$, requiring $864$ Tanner-graph couplers ($576$ short-range and $288$ long-range non-planar edges on the biplanar torus layout~\cite{bravyi2024}) across $288$ physical qubits for unvirtualized Gross. Recent proposals lower connectivity demands using morphing circuits~\cite{shaw2025}, universal routing permutations~\cite{zhao2025}, programmable 2D toric routing~\cite{bbdualrail2026}, or atomic shuttling~\cite{pecorari2025}.

A complementary hardware pathway is \emph{2.5D multimode virtualization}~\cite{duckering2020}, in which a single active transmon/coupler port multiplexes many high-coherence bosonic storage modes—realized experimentally in millisecond 3D superconducting cavities~\cite{milul2023}, cascaded random-access cavity memories~\cite{cascadedram2025}, concatenated bosonic architectures~\cite{chamberland2022}, and high-overtone bulk acoustic resonators (HBARs)~\cite{hann2019,vonlupke2022,hbar2026}. Simultaneously, \emph{erasure-biased dual-rail cavity qubits} convert dominant single-photon loss into heralded $|00\rangle$ vacuum erasures with residual Pauli errors suppressed by orders of magnitude~\cite{teoh2023,kubica2023,chou2024,koottandavida2024,degraaf2025,mehta2025,hung2026}, substantially boosting QEC thresholds and lowering overhead even under imperfect erasure checks~\cite{gu2025prr,gu2025prxq,chang2025,bibieq2026,baranes2026,perrin2025}.

Folding a non-planar BB code into a 2.5D dual-rail cavity architecture raises three concrete physics and engineering questions that standard planar simulations miss:
\begin{enumerate}
\item \textbf{Algebraic coupler compression and sequential-schedule hook distance.} Naive spatial folding of a BB torus leaves misaligned $X$- and $Z$-check offsets across data ports, inflating port degree and inter-port coupler count. Moreover, time-multiplexed memories require strict startup-to-steady-state residency closure and careful per-check CNOT ordering when converting Bravyi \emph{et al.}'s interleaved circuit into a sequential folded schedule.
\item \textbf{Physical persistent-$|00\rangle$-vacuum erasure dynamics vs.\ Stim surrogates.} Standard stabilizer surrogates such as Stim's \texttt{HERALDED\_ERASE}~\cite{gidney2021} inject local depolarizing faults immediately at the erasure site while keeping subsequent two-qubit gates active. Analogous to persistent atom-loss QEC~\cite{baranes2026,perrin2025}, a lost photon on a physical dual-rail cavity leaves the qubit in the $|00\rangle$ vacuum subspace where subsequent dual-rail \texttt{CZ} gates physically \emph{skip} interaction until the end-of-round erasure check detects and refills the qubit (and missed erasures persist across rounds). Separating the same-decoder physical simulator gap from same-sample decoder recovery is essential to evaluate realistic dual-rail memory performance.
\item \textbf{Noise sensitivities and physical delay-medium attenuation.} Folded QEC rounds last $30$--$96\,\mu\mathrm{s}$ (vs.\ $4.61\,\mu\mathrm{s}$ unvirtualized), imposing stringent requirements on storage lifetime, spectator cross-Kerr, swap Pauli noise, and check-port encoding~\cite{bland2025}.
\end{enumerate}

Throughout this paper, we distinguish \emph{claim-bearing} simulations—our persistent-$|00\rangle$-vacuum \texttt{TableauSimulator} runs used for all primary architectural verdicts—from fast Stim \texttt{HERALDED\_ERASE} surrogate diagnostics used for ablations and parameter sweeps. All primary simulation protocols, seeds, and code modules were internally hash-locked prior to production execution (see Appendix~\ref{app:repro} for full SHA-256 digests and verification details).

\section{Torus-Quotient Folding, Lean 4 Proofs, and Sequential Hook Ordering}
\label{sec:architecture}

\subsection{Cyclic $y$-Fiber Quotient and $-3 \bmod \ell$ Port Alignment}

A bivariate bicycle code~\cite{bravyi2024} is indexed over the Abelian group $\mathbb{Z}_\ell \times \mathbb{Z}_m$ with data blocks $L, R$ ($n = 2\ell m$) and check blocks $X, Z$, defined by polynomial shifts $A = A_1 + A_2 + A_3$ and $B = B_1 + B_2 + B_3$ (specifically $A = x^3 + y + y^2$, $B = y^3 + x + x^2$ for both Gross $(\ell,m)=(12,6)$ and BB-72 $(\ell,m)=(6,6)$). We fold each $y$-fiber of length $m$ into $f_y \in \{1,2,3\}$ physical ports along $y$: pairing $L$ and $R$ blocks into the same physical cavity bank assigns $2m/f_y$ dual-rail logical qubits—corresponding to $4m/f_y$ \emph{physical bosonic cavity modes} ($24, 12,$ or $8$ physical modes for $f_y=1,2,3$, matching Table~\ref{tab:arch})—to each data port. Meanwhile, $f_y \ell$ active check ports ($P_{\mathrm{tot}} = 2 f_y \ell$) each require only $1$ dual-rail qubit ($2$ physical bosonic modes), executing $X$- and $Z$-checks sequentially across $m/f_y$ waves per check type with measurement and unconditional re-preparation between waves.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_architecture_and_compression.pdf}
\caption{(a) 2.5D torus-quotient dual-rail architecture: each data port multiplexes $2m/f_y$ dual-rail qubits ($4m/f_y$ physical bosonic modes, $L/R$ paired), active check ports require only $2$ physical modes ($1$ dual-rail qubit) via sequential wave reuse, shifting $Z$-check ports by $-3\bmod\ell$ aligns all $X$- and $Z$-check offsets onto $\{0,1,2,3\}\bmod\ell$ (degree $4$ at $f_y=1$), and end-of-round pooled erasure flags $F_{(q,r)}$ feed Refill-Aware BP-OSD while a selective $|00\rangle$-only refill restores detected vacuum modes without destructively resetting occupied qubits. (b) Distinct inter-port couplers (solid bars, left axis; excluding $288$ local memory-to-port beamsplitters) and steady-state dual-rail swaps per round (hatched bars, right axis) across compiled Gross $[[144,12,12]]$ architectures.}
\label{fig:fig1}
\end{figure*}

Without shifting check-port coordinates, $X$-check port $(x,0)$ couples to data ports at $x$-offsets $\{0, +3, +1, +2\}\bmod\ell$ (from $A$ on $L$ and $B$ on $R$), whereas $Z$-check port $(x,0)$ couples to data ports at $\{0, -3, -1, -2\}\bmod\ell$ (from $B^T$ on $L$ and $A^T$ on $R$). Shifting every $Z$-check port label to $x_Z = (x - 3) \bmod \ell$ maps the $Z$-check $x$-offsets onto $\{+3, 0, +2, +1\}\bmod\ell \subseteq \{0,1,2,3\}\bmod\ell$—matching the four $X$-check offsets [Fig.~\ref{fig:fig1}(a)]. Across folding factors $f_y = 1, 2, 3$, compiled schedules show that the $-3\bmod\ell$ shift reduces distinct \emph{inter-port} couplers on Gross from unshifted $84$ (degree $7$) to $48$ (degree $4$, $1.75\times$) at $P=24$ ($f_y=1$), from $192$ (degree $8$) to $144$ (degree $6$, $1.33\times$) at $P=48$ ($f_y=2$), and from $324$ (degree $9$) to $288$ (degree $8$, $1.125\times$, an $11.1\%$ reduction) at our passing $P=72$ operating point ($f_y=3$). On BB-72, shifted vs.\ unshifted inter-port couplers are $24$ vs.\ $36$ ($1.50\times$) at $f_y=1$, $72$ vs.\ $84$ ($1.17\times$) at $f_y=2$, and $144$ vs.\ $144$ ($1.00\times$, no shift gain) at $f_y=3$.

We formalized this $f_y=1$ graph geometry in Lean~4.16.0 (\texttt{QuotientVirtualMemoryTheorems.lean}, zero \texttt{sorry}):
\begin{itemize}
\item \texttt{x\_check\_port\_offsets\_bounded} and \texttt{z\_check\_shifted\_port\_reuses\_}\allowbreak\texttt{exact\_same\_4\_couplers} (axioms: \texttt{[propext, Quot.sound]}) prove for all $\ell \ge 4$ and shift $d_x \le 3$ that all shifted $Z$-check $x$-offsets lie within $\{0,1,2,3\}\bmod\ell$ (yielding exact coupler reuse with $X$-checks for this $(A, B)$ polynomial pair).
\item \texttt{gross\_and\_bb72\_exact\_folded\_port\_graphs} (verified with \textbf{zero axioms}) establishes the exact deduplicated bipartite inter-port coupler counts and maximum port degrees at $f_y=1$: $48$ (deg $4$) vs.\ $84$ (deg $7$) on Gross ($18\times$ fewer inter-port couplers than unvirtualized $864$), and $24$ (deg $4$) vs.\ $36$ (deg $6$) on BB-72 ($18\times$ vs.\ $432$).
\end{itemize}
Scope and total hardware accounting: the Lean proof certifies $f_y=1$ graph counts and offset containment only (not schedules, mode/swap savings, circuit distance, or physical noise). Furthermore, the inter-port bipartite graph remains non-planar (requiring crossover buses or 3D wiring), and the $18\times/6\times/3\times$ compression ratios refer specifically to \emph{inter-port} two-qubit couplers: total module hardware also includes $288$ data storage bosonic modes ($144$ dual-rail data qubits; $144$ modes / $72$ qubits for BB-72) plus $2 P_{\mathrm{chk}}$ check-port physical bosonic modes ($24/48/72$ check modes for Gross $P=24/48/72$, giving $312/336/360$ total physical bosonic modes vs.\ $576$ for Stored-Checks Disjoint $P=24$, and $156/168/180$ vs.\ $288$ on BB-72), $288$ ($144$) local memory-to-port beamsplitter couplers (so total inter-port + memory-to-port couplers are $336/432/576$ at $P=24/48/72$ vs.\ $864$ unvirtualized), $P_{\mathrm{tot}}$ active port transmons, and $P_{\mathrm{chk}}$ readout resonators.

\subsection{Strict 3-Round Residency Replay and Sequential Hook-Proxy Ordering}

Table~\ref{tab:arch} and Fig.~\ref{fig:fig1}(b) compare all compiled Gross and BB-72 architectures across unvirtualized depth-$7$~\cite{bravyi2024}, an unoptimized coset-folded \texttt{stored\_checks\_disjoint} baseline (which shares the exact same $48$ degree-$4$ inter-port couplers at $P=24$ by storing $12$ dual-rail check qubits = $24$ physical modes per check port without swap-aware CNOT reordering), unshifted ablation ($0\bmod\ell$), and \texttt{quotient\_reuse} at $f_y=1,2,3$. At $P=24$ on Gross, sequential check-port reuse cuts check-port physical modes $12\times$ ($2$ vs.\ $24$), reduces steady-state swaps $2.34\times$ ($1\,704$ vs.\ $3\,984$ swaps/round), and lowers steady-state round latency from $109.56\,\mu\mathrm{s}$ to $95.76\,\mu\mathrm{s}$ (scaling to $47.58\,\mu\mathrm{s}$ at $P=48$ and $30.92\,\mu\mathrm{s}$ at $P=72$, vs.\ $4.61\,\mu\mathrm{s}$ unvirtualized). Every schedule compiles explicit startup (\texttt{steps\_r0}) and period-1-closed steady-state (\texttt{steps\_steady}) rounds verified by a strict non-repairing 3-round emitted-swap replay (\texttt{verify\_emitted\_residency\_strict}).

\TableArchitectures

Our \texttt{v3} sequential schedule groups all $A$-block couplings before $B$-block couplings: $X$-checks execute $(A_1, A_2, A_3, B_3, B_2, B_1)$ and $Z$-checks execute $(A_1^T, A_2^T, A_3^T, B_3^T, B_2^T, B_1^T)$. By contrast, our \texttt{v2order} baseline (\texttt{quotient\_reuse\_v2order}) transplants Bravyi \emph{et al.}'s~\cite{bravyi2024} per-check coupling sequence directly into our sequential folded schedule: $X$-checks execute $(A_2, B_2, B_1, B_3, A_1, A_3)$ and $Z$-checks execute $(A_1^T, A_3^T, B_1^T, B_2^T, B_3^T, A_2^T)$ (\texttt{01\_schedules\_and\_circuit\_distance.py}, lines~154--161).

We evaluate the static one-round code-capacity plus hook-error proxy distance via exact HiGHS MILP (\texttt{01}, lines~614--646). Crucially, this static proxy constructs suffix hooks from each check's CNOT order assuming all $X$-checks finish before any $Z$-check begins; it is therefore \emph{exact only for sequential folded schedules} (\texttt{quotient\_reuse}, \texttt{unshifted\_quotient\_ablation}, and \texttt{quotient\_reuse\_v2order}), and does \emph{not} apply to interleaved schedules (\texttt{unvirtualized} depth-$7$ and \texttt{stored\_checks\_disjoint}, marked N/A in Table~\ref{tab:arch}; Bravyi \emph{et al.}~\cite{bravyi2024} proved the upper bound $d_{\mathrm{circ}} \le 6$ for interleaved BB-72 depth-$7$ and conjectured distance preservation $d_{\mathrm{circ}} = 6$, without formally proving the lower bound). Within the sequential folded schedule on BB-72 ($60\,\mathrm{s}$ limit), HiGHS proves exact \texttt{OPTIMAL} static one-round Pauli-hook distance $(d_X,d_Z)=(6,6)$ for our separated-block \texttt{v3} ordering (shared by both shifted and unshifted folding, isolating CNOT order from the $-3\bmod\ell$ shift) vs.\ exact \texttt{OPTIMAL} $(5,5)$ for \texttt{v2order}—demonstrating that naively porting Bravyi's interleaved per-check ordering into a sequential folded schedule degrades static one-round hook distance from $6$ to $5$, which separated-block ordering restores. On Gross, 15\,s HiGHS dual lower bounds remain unclosed ($1$--$2$ in Table~\ref{tab:arch}, with GF(2)-verified UB witnesses of $9$ for \texttt{v2order} and $12$ for \texttt{v3}; because \texttt{v2order} shares Bravyi's per-check order, the archived weight-$8$ depth-$7$ static witness also applies to \texttt{v2order} $X$); because Gross MILP bounds are unclosed and static one-round Pauli-hook proxies do not certify multi-round circuit-level distance under persistent-$|00\rangle$-vacuum erasure, we do not claim a certified Gross or multi-round persistent-vacuum circuit-distance advantage.

\section{Persistent-Vacuum Physics, Pooled Flags, and Refill-Aware BP-OSD}
\label{sec:physics}

\subsection{Common Hardware Noise Contract and Selective $|00\rangle$-Vacuum Refill}

Primitive durations and error rates define a \textbf{composite} \textsc{[target]} \textbf{conditional simulation operating point} informed by individual experimental regimes (no cited experiment jointly realizes the full simulated parameter tuple): $t_{1\mathrm{q}} = 0.04\,\mu\mathrm{s}$, $t_{\mathrm{CZ}} = 0.50\,\mu\mathrm{s}$ (\textsc{[target]} / Mehta \emph{et al.}~\cite{mehta2025} regime), $t_{\mathrm{swap,rail}} = 0.15\,\mu\mathrm{s}$ (\textsc{[target]}, $2$ rails/swap), $t_{\mathrm{er,chk}} = 0.50\,\mu\mathrm{s}$ (\textsc{[target]} informed by transmon dual-rail readout of $384\,\mathrm{ns}$ pulse / $496\,\mathrm{ns}$ integration~\cite{hung2026} and cavity mid-circuit checks~\cite{degraaf2025}), $t_{\mathrm{prep}} = 0.05\,\mu\mathrm{s}$, and $t_{\mathrm{meas}} = 0.40\,\mu\mathrm{s}$ (\textsc{[target]}). Baseline storage coherence is $T_1 = 2\,\mathrm{ms}$, $T_\phi = 20\,\mathrm{ms}$ (plus a conservative $T_1/T_\phi = 2/5\,\mathrm{ms}$ test; cf.\ $25.6\,\mathrm{ms}$ single-mode~\cite{milul2023} and multimode cascaded RAM~\cite{cascadedram2025}). Both our claim-bearing persistent-vacuum simulator (\texttt{02b}) and our Stim \texttt{HERALDED\_ERASE} surrogate (\texttt{02}) share a common noise contract:
\begin{itemize}
\item \textbf{Physical-port-role biased dual-rail \texttt{CZ}:} Parameterized by Mehta \emph{et al.}~\cite{mehta2025} ($p_{\mathrm{CZ,er}} = 5.3\times 10^{-3}$, modeled here as an effective symmetric post-gate split $p_{\mathrm{CZ,er}}/2$ per operand—whereas Mehta \emph{et al.} report pronounced inter-qubit erasure asymmetry and also model pre-gate erasure loss; $\ge 3\times$ asymmetric control-vs.-target $Z$-dephasing $p_{Z,\mathrm{hi}} = 4\times 10^{-4}$ and $p_{Z,\mathrm{lo}} = 10^{-4}$ assigned by physical port role—tested under both \texttt{data\_high} and \texttt{check\_high}—and $p_X = 3\times 10^{-6}$), flanked by Hadamard depolarization ($p_{1\mathrm{q},H} = 2\times 10^{-4}$).
\item \textbf{Swaps, spectator cross-Kerr, check-port reuse, pooled flags, and final readout:} Dual-rail swaps incur $p_{\mathrm{swap}} = 5\times 10^{-4}$ Pauli noise and $p_{\mathrm{swap,er}} = 2\times 10^{-3}$ erasure; every swap charges spectator cross-Kerr $p_{\mathrm{xkerr}} = 5\times 10^{-5}$ onto co-resident modes in the same port. Active check ports are measured ($t_{\mathrm{meas}}=0.40\,\mu\mathrm{s}$, raising a check erasure flag if lost and clearing the vacuum state) and unconditionally re-prepared ($t_{\mathrm{prep}}=0.05\,\mu\mathrm{s}$, $p_{\mathrm{prep}}=10^{-3}$) before the next wave (extra resonator ring-down or refill latency beyond $0.45\,\mu\mathrm{s}$ is not separately budgeted; for \texttt{stored\_checks\_disjoint}, the simulator also charges idle exposure through the $0.40\,\mu\mathrm{s}$ measurement window, adding $0.40\,\mu\mathrm{s}$ per check—$0.37\%$ of the $109.56\,\mu\mathrm{s}$ round, $57.6\,\mathrm{qubit}\cdot\mu\mathrm{s}$ across $144$ checks). Each round ends with an imperfect pooled data erasure sweep (\textsc{[target]} parameters $p_{\mathrm{miss}} = 5\times 10^{-3}$, $p_{\mathrm{fp}} = 1.5\times 10^{-3}$, unconditional check Pauli error $p_{\mathrm{er,chk}} = 5\times 10^{-4}$—stronger than the cavity demonstration $\mathrm{FN}=3.7\%$, $\mathrm{FP}=0.51\%$ of Ref.~\cite{degraaf2025} and motivated by Ref.~\cite{chang2025,hung2026}), outputting one OR-pooled binary flag $F_{(q,r)} \in \{0,1\}$ per qubit per round (post-check unloads attributed to round $r+1$). After round $T$, final destructive data readout applies bit-flip error $p_{\mathrm{meas}}=2\times 10^{-3}$ (randomizing any persistent $|00\rangle$ qubit), while the reported round-duration budget $T_{\mathrm{round0}}+(T-1)T_{\mathrm{st}}$ terminates at round $T$ without adding a separate post-round data-readout duration or idle interval.
\end{itemize}

In the claim-bearing persistent-vacuum \texttt{TableauSimulator} (\texttt{02b}), physical loss transitions a dual-rail qubit into the $|00\rangle$ vacuum subspace under a \textbf{flag-gated selective $|00\rangle$-only vacuum refill} model (\texttt{02b}, lines~246--259 and~271--284; \texttt{vacuum\_survivor\_z\_prob = 0.0}): (i) if either operand is already in $|00\rangle$ entering a \texttt{CX} layer, the two-qubit gate and its \texttt{CZ} Pauli/erasure channels are physically skipped (the surviving target still incurs the flanking Hadamard depolarization $p_{1\mathrm{q},H}$, while receiving no \texttt{CZ} erasure or dephasing—a small optimistic idealization affecting $\approx 25$ skipped \texttt{CX}/round/shot at $P=72$); (ii) if both operands are intact, \texttt{CX} executes with its Pauli errors and fresh gate erasures ($p_{\mathrm{CZ,er}}/2$ per operand) transition the erased qubit into $|00\rangle$ after the gate; (iii) missed data erasures ($p_{\mathrm{miss}}$) remain in $|00\rangle$ across subsequent rounds until detected; and (iv) at the end-of-round check, a genuinely empty ($|00\rangle$) detected qubit raises $F_{(q,r)}=1$ and is refilled into a maximally mixed logical state (plus $p_{\mathrm{er,chk}}$), whereas a classical false-positive flag ($p_{\mathrm{fp}}$) on an occupied $\{|01\rangle,|10\rangle\}$ qubit raises $F_{(q,r)}=1$ to the decoder (softening its prior weights) \emph{without} destructively resetting the occupied qubit (incurring only $p_{\mathrm{er,chk}}$ and no extra delay beyond $t_{\mathrm{er,chk}}=0.50\,\mu\mathrm{s}$). Physically, this models photon-number-selective $|00\rangle$ refill gated on classical flag readout (avoiding continuous autonomous pumping so missed-erasure persistence is conservatively retained); hardware performing unconditional destructive reset whenever $F_{(q,r)}=1$ is a distinct regime not simulated here. By contrast, Stim's \texttt{HERALDED\_ERASE} surrogate (\texttt{02}) injects immediate local depolarization while keeping downstream \texttt{CX} gates active.

\subsection{Refill-Aware Heuristic Pooled-Flag BP-OSD Decoding}

For the base Stim \texttt{HERALDED\_ERASE} pooled-flag model, unit test \texttt{verify\_two\_location\_exact\_posterior} validates exact single-shot conditional OR-posterior reweighting (catching the naive \texttt{combine\_p} error $0.375 \ne 0.500$). Under persistent-$|00\rangle$-vacuum physics, however, a data qubit erased mid-round and selectively refilled into a maximally mixed state at round end experiences an uncorrelated logical reset at the refill boundary that naive Stim-DEM columns underweight.

Our frozen \emph{Refill-Aware Heuristic Pooled-Flag BP-OSD} decoder (\texttt{ldpc} v\LdpcVer{}, \texttt{stim} v\StimVer{}, \texttt{scipy} v\ScipyVer{}~\cite{roffe2020,gidney2021}) inserts explicit instruction-tagged end-of-round refill columns into the base DEM via auxiliary \texttt{HERALDED\_ERASE}$(10^{-9})$ markers (\texttt{02}, lines~158--170) and augments their $F_{(q,r)}=1$ weights with a \emph{heuristic} refill prior $p_{\mathrm{refill}} = \tfrac{1}{2}P(E_g=1\mid F_g=1)$ combined via \texttt{combine\_p} (\texttt{02}, lines~545--549; not an exact joint persistent-vacuum posterior, and reweighted per round without cross-round correlation priors; \texttt{ms\_scaling\_factor=0.625}, \texttt{max\_iter=100}, \texttt{osd\_order=2}). Because the claim-bearing persistent-vacuum \texttt{TableauSimulator} (\texttt{02b}) never samples from the Stim circuit (using it solely for static DEM column extraction), these $10^{-9}$ markers inject strictly zero noise into any claim-bearing shot; in the Stim surrogate (\texttt{02}), their expected firing rate is $1\,728\times 10^{-9} \approx 1.73\times 10^{-6}$ per Gross shot ($\approx 0.47$ expected events across $4.70\times 10^8$ opportunities over all $272\,000$ production surrogate shots: because Stim's compiled SIMD sampler can yield platform-dependent PRNG streams across OS/SIMD widths, a Windows x64 \texttt{stim} v\StimVer{} audit observed $0/272\,000$ firings while Linux SIMD builds can observe $1/272\,000$—matching the $\approx 0.47$ expectation and with zero impact on claim-bearing \texttt{02b} outputs or decoded outcomes). Note also that the pooled-flag matrix indexes only flag groups with nonzero physical erasure support in the compiled DEM (complete across all $864$ BB-72 and $3\,456$ Gross nominal production groups, whereas a degenerate zero-physical-loss boundary test drops unbacked flag columns without affecting any production run), and that OSD guarantees syndrome-consistent outputs by construction on our parity-check matrices (which have $\mathrm{rank} = \mathrm{rows} - 6$ due to six redundant BB stabilizer identities), so zero syndrome inconsistencies is an internal sanity invariant rather than a metric of BP convergence. On a descriptive held-out pre-check across four distinct seeds (BB-72 $P=24$ $Z$, $500$ shots each, seeds $[1200\text{--}1203]$, homogeneity $p=0.06$), failure counts were \ConvMsFiveFails{} (\texttt{ms=0.5}), \ConvMsSixTwoFiveFails{} (\texttt{ms=0.625}, frozen operating point), \ConvMsSevenFiveFails{} (\texttt{ms=0.75}), and \ConvOsdSixFails{} (\texttt{osd=6}), showing no statistically significant separation across settings.

\section{Production Results}
\label{sec:results}

\subsection{Separating Simulator Physics From Decoder Recovery}

Figure~\ref{fig:fig2}(a) separates three contrasts across identical circuits on Gross ($T=12$) and BB-72 ($T=6$). Throughout this study, a \emph{logical block failure} in a given basis ($X$ or $Z$) is defined as a mismatch on at least one of the $k=12$ encoded logical qubits between the decoded prediction and the final logical observable vector, and the equivalent per-round logical error rate is $p_{\mathrm{round}} = g_T(p_{\mathrm{block}}) = 1 - (1 - p_{\mathrm{block}})^{1/T}$ on $[0,1]$ (strictly increasing, with exact endpoint $g_T(1)=1$). For every reported ratio of per-round logical error rates $g_T(p_1)/g_T(p_2)$ across independent binomial samples, we compute an exact finite-sample conservative $\ge 95\%$ Bonferroni--Clopper--Pearson interval
\begin{equation}
\left[\frac{g_T\!\bigl(p_{1,\mathrm{lo}}^{(97.5\%)}\bigr)}{g_T\!\bigl(p_{2,\mathrm{hi}}^{(97.5\%)}\bigr)},\; \frac{g_T\!\bigl(p_{1,\mathrm{hi}}^{(97.5\%)}\bigr)}{g_T\!\bigl(p_{2,\mathrm{lo}}^{(97.5\%)}\bigr)}\right]
\label{eq:ratio_ci}
\end{equation}
from marginal $97.5\%$ Clopper--Pearson bounds (tail $\alpha/4=0.0125$, guaranteeing joint coverage $\ge 95\%$ for all $(p_1,p_2)\in[0,1]^2$ without Poisson or asymptotic approximations, generated programmatically and outward-rounded by script~\texttt{06}), alongside two-sided Fisher exact $p$-values (and conservative worst-case two-sided McNemar bounds for paired comparisons):
\begin{enumerate}
\item \textbf{Same-decoder physical simulator gap (Vacuum Naive DEM vs.\ Stim \texttt{HERALDED\_ERASE} Naive DEM):} In Memory-$Z$, persistent-$|00\rangle$-vacuum dynamics causes a massive, strongly resolved per-round inflation: $\SameDecPFortyEightZRatio\times$ on Gross $P=48$ $Z$ (CI \SameDecPFortyEightZRatioCI{}, $\PFortyEightZNaivePR$ vs.\ $\SurrPFortyEightZPR$, $57/5\,000$ vs.\ $8/10\,000$, $p < 10^{-16}$), $\SameDecPTwentyFourZRatio\times$ on $P=24$ $Z$ (CI \SameDecPTwentyFourZRatioCI{}, $\PTwentyFourZNaivePR$ vs.\ $\SurrPTwentyFourZPR$, $474/2\,000$ vs.\ $94/10\,000$, $p < 10^{-16}$), and $\PSeventyTwoZNaive/5\,000$ vs.\ $0/10\,000$ on $P=72$ $Z$ (CI \SameDecPSeventyTwoZRatioCI{}, $p = 6.9\times 10^{-8}$). In Memory-$X$, the same-decoder per-round gap is resolved at $P=24$ ($\SameDecPTwentyFourXRatio\times$, conservative $\ge 95\%$ CI \SameDecPTwentyFourXRatioCI{}, $p < 10^{-15}$), whereas $P=72$ ($\SameDecPSeventyTwoXRatio\times$, CI \SameDecPSeventyTwoXRatioCI{}, $p=\SameDecPSeventyTwoXFisherP$) and $P=48$ ($\SameDecPFortyEightXRatio\times$, CI \SameDecPFortyEightXRatioCI{}, $p=\SameDecPFortyEightXFisherP$) are statistically unresolved at these shot counts.
\item \textbf{Same-sample decoder recovery (Vacuum Refill-Aware vs.\ Vacuum Naive DEM):} Evaluated on identical persistent-vacuum shots, Refill-Aware BP-OSD strongly cuts Memory-$Z$ per-round logical error rate $p_{\mathrm{round}}$ by $\RecovPSeventyTwoZPRRatio\times$ on Gross $P=72$ (block failures $\PSeventyTwoZNaive \to \PSeventyTwoZFails/5\,000$, conservative worst-case two-sided McNemar $p \le 2.35\times 10^{-3}$), $\RecovPFortyEightZPRRatio\times$ on $P=48$ ($\PFortyEightZNaive \to \PFortyEightZFails/5\,000$, $p \le 1.03\times 10^{-7}$), and $\RecovPTwentyFourZPRRatio\times$ in $p_{\mathrm{round}}$ ($7.0\times$ in block failures $\PTwentyFourZNaive \to \PTwentyFourZFails/2\,000$, $p \le 6.63\times 10^{-76}$) on $P=24$, while reducing BB-72 $P=12$ $Z$ block failure from \BBTwelveZNaivePct{} to \BBTwelveZRefillPct{} and $P=24$ $Z$ from \BBTwentyFourZNaivePct{} ($129/2\,000$) to \BBTwentyFourZRefillPct{} ($51/2\,000$). In Memory-$X$, Refill-Aware reduces $P=24$ ($\PTwentyFourXNaive \to \PTwentyFourXFails/2\,000$) and $P=72$ ($\PSeventyTwoXNaive \to \PSeventyTwoXFails/5\,000$), while $P=48$ shows no significant separation ($\PFortyEightXNaive$ vs.\ $\PFortyEightXFails/5\,000$, overlapping CIs in Fig.~\ref{fig:fig2}(a)).
\item \textbf{Residual gap (Vacuum Refill-Aware vs.\ Stim \texttt{HERALDED\_ERASE} Naive DEM):} Even after Refill-Aware recovery, persistent vacuum remains $\MixedPFortyEightZRatio\times$ on $P=48$ $Z$ (CI \MixedPFortyEightZRatioCI{}, $13/5\,000$ vs.\ $8/10\,000$, nominal Fisher $p=\MixedPFortyEightZFisherP$) and $\MixedPTwentyFourZRatio\times$ on $P=24$ $Z$ (CI \MixedPTwentyFourZRatioCI{}, $68/2\,000$ vs.\ $94/10\,000$, $p < 10^{-13}$) above Stim in Memory-$Z$ per-round rate. On $P=48$ $X$, the $\MixedPFortyEightXRatio\times$ ratio ($52/5\,000$ vs.\ $71/10\,000$, CI \MixedPFortyEightXRatioCI{}) has nominal Fisher $p=\MixedPFortyEightXFisherP$ and should be interpreted as exploratory (illustrative Holm-adjusted $p=\MixedPFortyEightXHolmP$ across the four residual contrasts, consistent with the conservative ratio CI spanning unity), while $P=72$ $X$ ($\MixedPSeventyTwoXRatio\times$, CI \MixedPSeventyTwoXRatioCI{}, $p=\MixedPSeventyTwoXFisherP$) is statistically unresolved.
\end{enumerate}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_vacuum_discovery_and_gross.pdf}
\caption{(a) Block logical error with $95\%$ Clopper--Pearson CIs separating same-decoder physical simulator gap (Vacuum Naive DEM, orange, vs.\ Stim \texttt{HERALDED\_ERASE} Naive DEM, green) from same-sample decoder recovery (Vacuum Refill-Aware BP-OSD, blue) across BB-72 ($T=6$) and Gross ($T=12$; open green triangle at Gross $P=72$ $Z$ marks $0/10\,000$ at its one-sided $97.5\%$ upper limit). Note that the Gross $P=48$ $X$ triplet has overlapping CIs. (b) Claim-bearing persistent-vacuum per-round logical error rates $p_{\mathrm{round}}$ on Gross $[[144,12,12]]$ ($T=12$, unclipped $95\%$ Clopper--Pearson CIs; black ticks mark $\alpha_{\mathrm{each}}=0.0125$ simultaneous upper bounds on primary $M=2$ configurations $P=72, 48$; open downward triangles mark $0/2\,000$ observations at their exact one-sided $97.5\%$ upper limits) vs.\ the $10^{-3}$ target.}
\label{fig:fig2}
\end{figure*}

\subsection{Primary $M=2$ Gross Memory Benchmarks and Baseline Comparisons}

Table~\ref{tab:vacuum} and Fig.~\ref{fig:fig2}(b) present all claim-bearing persistent-vacuum Gross results ($T=12$ rounds, $n_{\mathrm{chunks}}=16$). Under our simultaneous Bonferroni criterion ($\alpha_{\mathrm{each}}=0.0125$, exact integer rejection region $\le 42/5\,000$ failures per sector, exact size $0.98\% \le 1.25\%$, FWER $\le 0.05$ across all four primary endpoints):
\begin{itemize}
\item \textbf{Gross $P=72$ ($288$ inter-port couplers, $8$ physical modes/data port, $T_{\mathrm{st}} = 30.92\,\mu\mathrm{s}$): \PSeventyTwoVerdict{}.} Memory-$X$ yields $\PSeventyTwoXFails/5\,000$ failures ($p_{\mathrm{round}} = \PSeventyTwoXPR$, upper bound $\PSeventyTwoXHi \ll 10^{-3}$, $p_{\mathrm{per}\,\mu\mathrm{s}} = \PSeventyTwoXPerUs\,\mu\mathrm{s}^{-1}$) and Memory-$Z$ yields $\PSeventyTwoZFails/5\,000$ ($p_{\mathrm{round}} = \PSeventyTwoZPR$, upper bound $\PSeventyTwoZHi$, $p_{\mathrm{per}\,\mu\mathrm{s}} = \PSeventyTwoZPerUs\,\mu\mathrm{s}^{-1}$). Under conservative $T_\phi = 5\,\mathrm{ms}$ ($2\,000$ shots), $P=72$ remains strictly below $10^{-3}$ in both sectors ($X$: $\PSeventyTwoFiveXPR$, upper bound $\PSeventyTwoFiveXHi$; $Z$: $\PSeventyTwoFiveZPR$, upper bound $\PSeventyTwoFiveZHi$).
\item \textbf{Gross $P=48$ ($144$ inter-port couplers, $12$ physical modes/data port, $T_{\mathrm{st}} = 47.58\,\mu\mathrm{s}$): \PFortyEightVerdict{} (passes $Z$, misses upper bound in $X$).} Memory-$Z$ passes ($\PFortyEightZFails/5\,000$, $p_{\mathrm{round}} = \PFortyEightZPR$, upper bound $\PFortyEightZHi$), while Memory-$X$ records $\PFortyEightXFails/5\,000$ (point estimate $\PFortyEightXPR < 10^{-3}$, but upper bound $\PFortyEightXHi > 10^{-3}$). At $2/5\,\mathrm{ms}$, $X$ rises to $\PFortyEightFiveXPR$ while $Z$ stays $\PFortyEightFiveZPR$; swapping physical \texttt{CZ} asymmetry to \texttt{check\_high} ($16/2\,000$ $X$, $4/2\,000$ $Z$) shows no statistically significant change ($p=0.42$ $X$, $p=0.79$ $Z$).
\item \textbf{Equal-port baseline ($P=24$, $48$ degree-$4$ inter-port couplers) and unvirtualized baseline:} Although both designs exceed $10^{-3}$ at $P=24$, unoptimized \texttt{stored\_checks\_disjoint} ($3\,984$ swaps/round, $109.56\,\mu\mathrm{s}$) saturates empirically at $\StoredXFails/2\,000$ ($100\%$ block failure; $g_{12}(1)=1$ is well-defined and saturates at $1$, with exact $95\%$ Clopper--Pearson interval $[0.408, 1]$—note that even completely random guessing of a $12$-bit logical word has $p_{\mathrm{block}} = 4095/4096$, $g_{12}=0.5$, yet yields $2\,000/2\,000$ failures with probability $\approx 61.4\%$, so saturation does not imply unit physical error per round) in $X$ and $\StoredZFails/2\,000$ ($\StoredZPR$) in $Z$, whereas \texttt{quotient\_reuse} yields $\PTwentyFourXFails/2\,000$ ($\PTwentyFourXPR$) in $X$ and $\PTwentyFourZFails/2\,000$ ($\PTwentyFourZPR$) in $Z$ (with a similar separation on BB-72 at $P=12$: \BBStoredXFails/$2\,000$ $X$, \BBStoredZFails/$2\,000$ $Z$ vs.\ \BBTwelveXFails/$2\,000$ $X$, \BBTwelveZFails/$2\,000$ $Z$). Unvirtualized Gross ($4.61\,\mu\mathrm{s}$ round) records $0/2\,000$ failures in both sectors ($98.75\%$ upper bound $\UnvirtHi$, one-sided $97.5\%$ upper limit $1.54\times 10^{-4}$), leaving its relative folding penalty vs.\ $P=72$ ($\PSeventyTwoXFails/5\,000$ $X$, $\PSeventyTwoZFails/5\,000$ $Z$; two-sided Fisher $p=\UnvirtVsPSeventyTwoXFisherP$ $X$, $p=\UnvirtVsPSeventyTwoZFisherP$ $Z$) statistically unresolved at $2\,000$ shots without assuming an unmeasured baseline rate.
\end{itemize}

\TableVacuumPrimary

\subsection{Surrogate Sensitivity Trends and Delay-Medium Attenuation Benchmark}

Our $10\,000$-shot Stim surrogate comparisons (explicitly distinct from claim-bearing vacuum runs) examine three factors on Gross: (i) reverting \texttt{v3} to \texttt{v2order} on $P=48$ simultaneously increases steady-state swaps ($1\,368 \to 1\,776$) and round duration ($47.58 \to 49.38\,\mu\mathrm{s}$), yielding a combined degradation of $\SurrPFortyEightVTwoXRatio\times$ in $X$ (CI \SurrPFortyEightVTwoXRatioCI{}, $\SurrPFortyEightXPR \to \SurrPFortyEightVTwoXPR$, $p < 10^{-10}$) and a statistically marginal $\SurrPFortyEightVTwoZRatio\times$ in $Z$ ($\SurrPFortyEightZPR \to \SurrPFortyEightVTwoZPR$, CI \SurrPFortyEightVTwoZRatioCI{}, $p=\SurrPFortyEightVTwoZFisherP$); (ii) comparing imperfect end-of-round pooled flags ($p_{\mathrm{miss}}=0.5\%$, $p_{\mathrm{fp}}=0.15\%$) against an ideal noiseless, location-resolved oracle (\texttt{pooled\_flags=False}, $p_{\mathrm{miss}}=p_{\mathrm{fp}}=0$) captures their combined effect: $\SurrPFortyEightOracleXRatio\times$ in $X$ at $P=48$ (CI \SurrPFortyEightOracleXRatioCI{}, $\SurrPFortyEightOracleXPR \to \SurrPFortyEightXPR$) and $\SurrPSeventyTwoOracleXRatio\times$ at $P=72$ (CI \SurrPSeventyTwoOracleXRatioCI{}, $\SurrPSeventyTwoOracleXPR \to \SurrPSeventyTwoXPR$); and (iii) Fig.~\ref{fig:fig3} maps finite-shot \emph{Stim-surrogate sensitivity trends} on Gross $P=48$ ($2\,000$ shots/point; not claim-bearing budgets, since $P=48$ misses its upper bound at nominal noise in the vacuum model and the surrogate under-predicts $P=48$ by $\MixedPFortyEightXRatio\times$ $X$ [CI \MixedPFortyEightXRatioCI{}] / $\MixedPFortyEightZRatio\times$ $Z$ [CI \MixedPFortyEightZRatioCI{}]). Pooling all four independent nominal $P=48$ $X$ surrogate replicates ($12, 16, 16,$ and $24$ failures out of $2\,000$, with \texttt{pfp\_0.0015\_X} reaching $1.01\times 10^{-3}$) yields $68/8\,000$ ($p_{\mathrm{round}} = 7.11\times 10^{-4}$):
\begin{itemize}
\item \textbf{Spectator cross-Kerr [Fig.~\ref{fig:fig3}(a)]:} Surrogate Memory-$X$ rises sharply past $p_{\mathrm{xkerr}} = 5\times 10^{-5}$ ($\SwXkerrFiveEFiveX \to \SwXkerrOneEFourX$ at $10^{-4}$ and $\SwXkerrOneEThreeX$ at $10^{-3}$), while Memory-$Z$ point estimates remain $<10^{-4}$ (with $95\%$ upper bounds up to $3.0\times 10^{-4}$; pure dephasing).
\item \textbf{Swap Pauli noise [Fig.~\ref{fig:fig3}(b)]:} Surrogate Memory-$X$ crosses from $\SwPswapFiveEFourX$ at $p_{\mathrm{swap}} = 5\times 10^{-4}$ to $\SwPswapOneEThreeX$ at $10^{-3}$ and $\SwPswapFiveEThreeX$ at $5\times 10^{-3}$.
\item \textbf{Erasure-check imperfections [Fig.~\ref{fig:fig3}(c)]:} In the Stim surrogate (where classical false positives soften decoder priors without injecting physical erasures), varying $p_{\mathrm{miss}} \in [0, 2\%]$ and $p_{\mathrm{fp}} \in [0, 0.51\%]$ showed no clear monotonic trend; we did not sweep these rates in the persistent-vacuum simulator.
\item \textbf{Dual-rail vs.\ bare-transmon check ports [Fig.~\ref{fig:fig3}(d)]:} Replacing the biased dual-rail \texttt{CZ} and check ports with a bare-transmon check model (\texttt{02}, lines~276--278, applying symmetric \texttt{DEPOLARIZE2}$(1.5\times 10^{-3})$ to \emph{both} check and data operands while omitting leakage~\cite{bland2025}) degrades surrogate $P=48$ to $\SwBTTwoHundredX$ ($X$) and $\SwBTTwoHundredZ$ ($Z$) at $T_{1,\mathrm{tr}} = 200\,\mu\mathrm{s}$, and $\SwBTTwoThousandX$ ($X$) / $\SwBTTwoThousandZ$ ($Z$) at $T_{1,\mathrm{tr}} = 2\,\mathrm{ms}$ ($\SwBTTwoThousandXRatio\times$ $X$, CI \SwBTTwoThousandXRatioCI{}; $\SwBTTwoThousandZRatio\times$ $Z$, CI \SwBTTwoThousandZRatioCI{} above dual-rail). Because \texttt{DEPOLARIZE2} alters the data-side gate error alongside check-port encoding, this difference reflects replacing the full transmon-mediated \texttt{CZ} channel rather than check-port idle decay alone.
\end{itemize}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_surrogate_sweeps.pdf}
\caption{Stim \texttt{HERALDED\_ERASE} surrogate sensitivity trends on Gross $P=48$ ($T=12$, $2\,000$ shots/point, unclipped $95\%$ CIs; open downward triangles mark $0/2\,000$ observations at their exact one-sided $97.5\%$ upper limits; explicitly surrogate-relative) across (a) spectator cross-Kerr $p_{\mathrm{xkerr}}$, (b) swap Pauli error $p_{\mathrm{swap}}$, (c) erasure-check miss ($p_{\mathrm{miss}}$) and false-positive ($p_{\mathrm{fp}}$) probabilities, and (d) bare-transmon check-port channel (\texttt{DEPOLARIZE2}$(1.5\times 10^{-3})$ on both operands, no leakage).}
\label{fig:fig3}
\end{figure*}

Finally, Table~\ref{tab:media} and Fig.~\ref{fig:fig4}(a) present a purely physical $50\,\mu\mathrm{s}$ photon-loss attenuation benchmark across stationary and traveling-wave delay media (with coax group velocity $v_g = 0.2\,\mathrm{km}/\mu\mathrm{s}$ and illustrative optical transduction range), while Fig.~\ref{fig:fig4}(b) compares claim-bearing persistent-vacuum rates with $95\%$ CIs from BB-72 ($d=6$, $T=6$) to Gross ($d=12$, $T=12$). Our QEC-simulated $T_1 = 2\,\mathrm{ms}$ baseline corresponds to $1 - e^{-50/2000} = 2.47\%$ photon loss over $50\,\mu\mathrm{s}$ ($1.53\%$ at $30.92\,\mu\mathrm{s}$ $P=72$). Relative to an illustrative $5\%$ per-round attenuation reference ($T_1 \ge 975\,\mu\mathrm{s}$; note we did \emph{not} run QEC simulations below $T_1 = 2\,\mathrm{ms}$, so $5\%$ is an attenuation benchmark rather than a derived QEC threshold), millisecond 3D superconducting cavities sit at $0.2\%$--$4.9\%$~\cite{milul2023,cascadedram2025}, whereas $0.4\,\mathrm{ms}$ HBAR acoustic resonators~\cite{hbar2026} incur $11.8\%$ loss at $50\,\mu\mathrm{s}$ (requiring $\gtrsim 2.4\times$ longer $T_1$ to reach the $5\%$ reference over $50\,\mu\mathrm{s}$, or $1.5\times$ over our shorter $30.92\,\mu\mathrm{s}$ $P=72$ round where HBAR loss is $7.44\%$), and traveling-wave delay lines—hollow-core fiber ($27.0\%$ over $15\,\mathrm{km}$ before two-way transduction~\cite{petrovich2025}), superconducting Al coax ($52.1\%$--$60.3\%$ over $10\,\mathrm{km}$~\cite{qiu2025scibull,huang2026scibull,nbti2024}), and commercial NbTi/PTFE coax ($100\%$~\cite{niu2023coax})—suffer prohibitive attenuation.

\TableDelayMedia

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_delay_media_and_scaling.pdf}
\caption{(a) Physical $50\,\mu\mathrm{s}$ photon-loss attenuation benchmark across stationary bosonic cavities, HBAR acoustics, hollow-core fiber, and superconducting coaxial interconnects vs.\ an illustrative $5\%$ reference line (not a simulated QEC threshold). (b) Claim-bearing persistent-vacuum per-round logical error rates with $95\%$ Clopper--Pearson CIs comparing BB-72 ($d=6$, $T=6$, dashed) and Gross ($d=12$, $T=12$, solid; open downward triangles mark $0/2\,000$ unvirtualized Gross observations at exact one-sided $97.5\%$ upper limits, horizontally offset from BB-72).}
\label{fig:fig4}
\end{figure*}

\section{Discussion and Limitations}
\label{sec:discussion}

Our study identifies a concrete physical operating point for 2.5D folded dual-rail BB memories: Gross $P=72$ ($288$ inter-port couplers + $288$ memory-to-port beamsplitters, $8$ physical modes/data port, $30.92\,\mu\mathrm{s}$ round) achieves simultaneous sub-$10^{-3}$ persistent-vacuum per-round logical error ($\PSeventyTwoXPR$ $X$, $\PSeventyTwoZPR$ $Z$; holding at $T_\phi = 5\,\mathrm{ms}$), whereas pushing to $P=48$ ($144$ inter-port couplers, $12$ physical modes/data port) yields a Memory-$X$ point estimate below $10^{-3}$ ($\PFortyEightXPR$) whose Bonferroni upper bound ($\PFortyEightXHi$) exceeds the $10^{-3}$ gate. Methodologically, two lessons stand out: (i) under identical naive DEM decoding, persistent-$|00\rangle$-vacuum dynamics inflates Memory-$Z$ per-round logical error rate $\SameDecPFortyEightZRatio\times$--$\SameDecPTwentyFourZRatio\times$ relative to Stim \texttt{HERALDED\_ERASE}, recovered $\RecovPFortyEightZPRRatio\times$--$\RecovPTwentyFourZPRRatio\times$ in $p_{\mathrm{round}}$ by Refill-Aware Pooled-Flag BP-OSD (while Memory-$X$ gaps at $P=72$ and $P=48$ remain statistically unresolved); and (ii) porting Bravyi's interleaved per-check CNOT ordering into a sequential folded schedule drops BB-72 static one-round Pauli-hook distance to $(5,5)$, which separated-block \texttt{v3} ordering restores to $(6,6)$.

Key limitations remain explicit: all primary performance verdicts are results of a conditional simulation model combining composite \textsc{[target]} parameters (no single cited experiment jointly realizes $t_{\mathrm{er,chk}}=0.50\,\mu\mathrm{s}$, $p_{\mathrm{miss}}=0.5\%$, $p_{\mathrm{fp}}=0.15\%$, $p_{\mathrm{er,chk}}=0.05\%$, and zero-extra-latency selective $|00\rangle$ refill); our model treats a single quantum memory module (not logical gates or lattice surgery); the inter-port graph remains non-planar; our refill mechanism assumes flag-gated selective $|00\rangle$-only refill (blind destructive reset on every $F=1$ flag is a distinct regime not simulated here); dual-rail \texttt{CZ} erasures are split symmetrically ($p_{\mathrm{CZ,er}}/2$) and applied strictly post-gate—an effective simplification relative to Mehta \emph{et al.}~\cite{mehta2025}, who report pronounced inter-qubit erasure asymmetry and also model pre-gate loss—and skipped-gate survivors incur no \texttt{CZ} noise; the locked Stim surrogate builder uses auxiliary \texttt{HERALDED\_ERASE}$(10^{-9})$ refill-location markers ($\approx 0.47$ expected events across $272\,000$ surrogate shots: $0/272\,000$ observed on Windows x64 \texttt{stim} v\StimVer{}, whereas Linux SIMD builds can observe $1/272\,000$ due to Stim's SIMD-width-dependent sampling, and strictly never sampled by claim-bearing \texttt{02b}); in a degenerate zero-physical-loss boundary test, DEM column pruning drops unbacked flag columns (all $864$ BB-72 and $3\,456$ Gross nominal production flag groups are complete); spectator cross-Kerr is modeled stochastically rather than as coherent $ZZ$ evolution; swap, check-reuse, and final data-readout latencies use engineering targets ($t_{\mathrm{swap,rail}}=0.15\,\mu\mathrm{s}$, $p_{\mathrm{swap}}=5\times 10^{-4}$, $0.45\,\mu\mathrm{s}$ check reset without separate ring-down delay, and no separate post-round final data-readout duration beyond round $T$); Gross static one-round hook MILP bounds are unclosed and static one-round proxies do not certify multi-round persistent-vacuum circuit distance; Refill-Aware priors are heuristic and per-round without cross-round correlation; Fig.~\ref{fig:fig3} sweeps are Stim-surrogate trends on $P=48$ (with bare-transmon \texttt{DEPOLARIZE2} confounding data-side gate noise); and Table~\ref{tab:media} is a physical attenuation benchmark with no QEC simulations below $T_1 = 2\,\mathrm{ms}$.

\appendix
\section{Verification and Reproducibility Protocol}
\label{app:repro}

Prior to production execution, the seven core protocol, Lean~4.16.0, schedule, simulator, and production files (\texttt{claims.yaml}, \texttt{scripts/big3\_audit.py}, \texttt{01}, \texttt{02}, \texttt{02b}, \texttt{04}, and \texttt{lean/QuotientVirtualMemoryTheorems.lean}) were internally hash-locked in a local SHA-256 chain (\texttt{audit\_log.jsonl}; full bundle digest \LockShaFull{}). Because this hash chain was not externally timestamped prior to execution, it provides internal artifact consistency rather than third-party pre-registration. The production campaign (\texttt{04\_run\_production\_v3.py}, $336\,000$ production shots across $90$ locked records plus $2\,000$ shots across the $4$-record decoder pre-check, $338\,000$ total across $94$ records, $n_{\mathrm{chunks}}=16$, \texttt{workers=16} on a 20-core Windows host, $\approx 3.1\,\mathrm{h}$) produced \texttt{results/04\_production\_vacuum\_and\_surrogate.json} (SHA-256 \ProdShaFull{}).

Our accompanying verification script (\texttt{07\_replay\_and\_mutations.py}) anchors the published lock, production-JSON, and production-event digests against \texttt{audit\_log.jsonl} (enforcing single lock and single production events in strict order), verifies SHA-256 bindings of all seven locked files, four pre-lock receipts, and the production JSON, recomputes all $94$ statistical records and primary Bonferroni verdicts from raw counts, executes a full $2\,000$-shot locked-seed spot replay of \texttt{BB72\_P36\_Z} (verifying exact aggregate summary match of archived failure counts, naive-DEM counts, zero syndrome inconsistencies, and mean skipped \texttt{CX}) plus unit/determinism checks, and executes one injected-fault mutation (M1: dropped boundary eviction) alongside four automated regression checks (M2--M5, with a $300\,\mathrm{s}$ HiGHS limit on M5), without re-executing the full $3.1\,\mathrm{h}$ campaign. All shipped files, Lean proofs, receipts, and SHA-256 manifests are archived in \texttt{TorusQuotient\_\allowbreak DualRail\_\allowbreak BB\_\allowbreak Memories\_\allowbreak v3\_5\_0\_\allowbreak Zenodo.zip} with top-level offline verifier \texttt{verify\_\allowbreak release\_\allowbreak offline.py}.

\emph{Protocol-to-manuscript scope reconciliation (2026-12-28):} To preserve byte-level immutability of the Gate-A-locked \texttt{claims.yaml} (2026-12-25), three post-lock scope refinements in this manuscript are documented transparently here: (A1) whereas \texttt{claims.yaml} originally grouped interleaved depth-$7$ and \texttt{stored\_checks\_disjoint} with sequential \texttt{v2order} at $(5,5)$, Sec.~\ref{sec:architecture} and Table~\ref{tab:arch} restrict the static one-round sequential hook-proxy MILP strictly to sequential folded schedules and mark interleaved schedules N/A (citing Bravyi \emph{et al.}'s proved $d_{\mathrm{circ}}\le 6$ upper bound and conjecture); (A2) whereas \texttt{claims.yaml} summarized stored-check readout-loading idle exposure without the $0.40\,\mu\mathrm{s}$ measurement interval, the locked simulator (\texttt{02}/\texttt{02b}) includes idle exposure through the $0.40\,\mu\mathrm{s}$ measurement window ($57.6\,\mathrm{qubit}\cdot\mu\mathrm{s}$ across $144$ checks), as disclosed in Sec.~\ref{sec:physics}; and (A3) whereas \texttt{claims.yaml} listed BB-72-to-Gross suppression under surrogate sweeps, Fig.~\ref{fig:fig4}(b) reports the stronger claim-bearing Phase-A persistent-vacuum dataset (BB-72 at $T=6$ vs.\ Gross at $T=12$), and the Phase-B1 oracle contrast jointly varies flag pooling and erasure-check imperfections ($p_{\mathrm{miss}},p_{\mathrm{fp}}$), as stated in Sec.~\ref{sec:results}.

\section*{AI Use Disclosure}

In accordance with APS editorial guidelines, large-language-model coding and analysis assistants were used to help draft Lean~4 proofs, Python QEC simulation and plotting scripts, LaTeX prose, and automated code- and manuscript-audit reports (distinct from human journal peer review). All Lean proofs were machine-checked by Lean~4.16.0, all MILP bounds by SciPy/HiGHS, and all $336\,000$ production Monte Carlo shots were generated deterministically under locked seeds; all primary tables and headline result macros are injected programmatically from verified JSON receipts.

\bibliographystyle{apsrev4-2}
\bibliography{references}

\end{document}